\documentclass[reqno,12pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\hypersetup{pdftitle={Polynomial lawlessness growth of branch groups},
    pdfsubject={Contributor: Sławomir Borzdyński}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\G}{\Gamma}
\newcommand{\A}{\mathcal A}
\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\ZZ}{\mathbb Z}

\begin{document}
\title[Polynomial lawlessness growth]{Polynomial lawlessness growth of branch groups}
\author[Contributor: S. Borzdyński]{\NoCaseChange{Contributor: Sławomir Borzdyński}}
\date{December 29, 2026}
\thanks{\textbf{AI disclosure.} AI systems generated the arguments, proofs, code and \LaTeX{} source under the contributor's supervision.
Anthropic's Claude developed the original weighted return argument, wrote the first proofs and programs, searched the literature and drafted the paper.
OpenAI Codex checked and revised the manuscript, introduced the cubic weights on consecutive returns, improved the exponents, supplied the complexity function in Proposition \ref{prop:complexity} and revised the Lean formalization and tests.
The question and the construction in Section \ref{sec:pair} come from earlier notes of the same project, which were also prepared with AI systems, including OpenAI Codex.
The proofs have not been independently refereed.}

\begin{abstract}
    The lawlessness growth of a group measures how long the elements must be on which a word of length at most $n$ takes a nontrivial value.
    We prove that it is at most polynomial for every finitely generated group which is weakly regular branch over a finitely generated subgroup.
    One tuple of polynomial length even serves all nontrivial words of length at most $n$.
    For the first Grigorchuk group we obtain the upper bound $Cn^{14}$, disproving Bradford's conjecture of superpolynomial growth.
    For fixed $k$ and prime $p$, the girth of a uniform random $k$-tuple in a Sylow $p$-subgroup of the symmetric group on $p^N$ points is at least $p^{\delta N}$ with probability tending to one.
    For $p=2$ one can take $\delta=1/10$.
    We also give a logarithmic complexity function for the separation of repeated letters, proving two conjectures of Gamburd, Hoory, Shahshahani, Shalev and Vir\'ag.
    The proof assigns weight $h^{-3}$ to consecutive visits to the same vertex at distance $h$ along a reduced path.
    At least four fifths of this weight comes from intervals in which some edge occurs exactly once.
\end{abstract}

\maketitle

\section{Introduction}

Let $G$ be a group with a finite generating set, and let $|g|$ be the word length.
Let $w$ be a nontrivial reduced word in the letters $x_1^{\pm1},\dots,x_k^{\pm1}$.
The \emph{complexity} of $w$ in $G$ is the least sum $|g_1|+\dots+|g_k|$ over all tuples in $G$ with $w(g_1,\dots,g_k)\ne1$.
For $k\ge2$ it is finite for all $w$ precisely when $G$ is \emph{lawless}, that is, satisfies no group law.
For a fixed $k\ge2$ and a lawless group $G$ the \emph{lawlessness growth} $\A_G(n)$ in rank $k$ is the largest complexity of a nontrivial word of length at most $n$.
Bradford \cite{Br2024} introduced this function and proved that it is bounded if and only if $G$ has a nonabelian free subgroup.
Bradford and Willis \cite{BrWi2025} showed that every unbounded nondecreasing function is equivalent to the lawlessness growth of some group.

Weakly branch groups are lawless by a theorem of Ab\'ert \cite{Ab2005}, and many of them have no nonabelian free subgroup.
The main example is the first Grigorchuk group $\G$ \cite{Gr1980}, in which every element has finite order.
Bradford proved in \cite[Theorem 1.4]{Br2024} that
$$
    c\,n^{2/3}\le\A_\G(n)\le\exp(Cn).
$$
In the same paper it is conjectured that $\A_\G$ grows faster than every polynomial.
We give a polynomial upper bound, uniform in the rank.

\subsection{Results}
Let $d\ge2$, let $X$ be a set with $d$ elements and let $T$ be the rooted tree with the vertex set $X^*$ of finite words.
A vertex $v$ is \emph{below} $u$ if $u$ is a prefix of $v$.
Groups act on $T$ from the right by automorphisms, that is, by bijections which preserve the length and the prefix relation.

\begin{definition}\label{def:lamps}
    A finitely generated group $G$ of automorphisms of $T$ satisfies condition (L) if there are an integer $c\ge1$ and constants $C_0,\Lambda\ge1$ such that for each vertex $u$ whose length is divisible by $c$ there is $\lambda_u\in G$ with $|\lambda_u|\le C_0\Lambda^{|u|}$ which fixes all vertices not below $u$ and moves some vertex $uz$ with $z\in X^c$.
\end{definition}

For $x\in X$ and an automorphism $k$ let $\iota_x(k)$ be the automorphism which acts below $x$ in the same way as $k$ acts on $T$ and fixes all vertices not below $x$.
A group $G$ is \emph{weakly regular branch} over a nontrivial subgroup $K$ if $\iota_x(K)\subset K$ for all $x\in X$.
If $K$ is finitely generated, then $G$ satisfies (L) by a short argument given in Section \ref{sec:branch}.
This covers all finitely generated groups which are regular branch over a subgroup of finite index, among them $\G$ and the Gupta--Sidki groups \cite{BaGrSu2003}.
The Basilica group \cite{GrZu2002} also satisfies (L).

\begin{theorem}\label{thm:main}
    Suppose that $G$ satisfies (L).
    There is a constant $C$, depending only on $G$ and its generating set, such that for all $k,n\ge1$ the following holds.
    \begin{enumerate}
        \item[(a)] Every nontrivial reduced word $w$ of length at most $n$ in $k$ letters has complexity at most $Cn^C$.
        In particular $\A_G(n)\le Cn^C$.
        \item[(b)] There are $g_1,\dots,g_k\in G$ of length at most $C(n\log_2(2k))^C$ such that $w(g_1,\dots,g_k)\ne1$ for all nontrivial reduced words $w$ of length at most $n$.
    \end{enumerate}
\end{theorem}

\begin{corollary}\label{cor:grig}
    For the first Grigorchuk group there are $c,C>0$ with
    $$
        c\,n^{0.853}\le\A_\G(n)\le C\,n^{14}\qquad(n\ge1).
    $$
\end{corollary}

The lower bound is \cite[Corollary 1.2]{Bo2026} and comes from the words $x^{2^j}$.
For the standard generators the proof gives the upper bound $8n^{14}$.

By part (b) applied with $2n$ in place of $n$, the ball of radius $n$ in a free group appears in $\G$ at a polynomial scale.
Bartholdi and Erschler \cite[Corollary 6.12]{BaEr2015} proved a qualitative statement of this kind, with tuples that generate $\G$.
Our tuples need not generate $\G$.

The theorem does not extend to all weakly branch groups.
Petschick \cite[Section 5]{Pe2023} constructed a finitely generated weakly branch group, acting on a tree with rapidly growing valencies, whose lawlessness growth is faster than every polynomial, and even faster than every fixed iteration of the exponential function.

The second application concerns finite groups.
Let $W_N(p)$ be the group of all automorphisms of the first $N$ levels of the $p$-regular rooted tree which permute the children of each vertex by powers of a fixed $p$-cycle.
It is the $N$-fold iterated wreath product of cyclic groups of order $p$ and a Sylow $p$-subgroup of the symmetric group on $p^N$ points.
The \emph{girth} of a tuple $(g_1,\dots,g_k)$ is the least length of a nontrivial reduced word with $w(g_1,\dots,g_k)=1$.

\begin{theorem}\label{thm:sylow}
    For every prime $p$ there is $\delta>0$ for which both assertions below hold.
    For $p=2$ one can take $\delta=1/10$ in (a) and $\delta=1/7$ in (b).
    \begin{enumerate}
        \item[(a)] For each $k\ge1$ the girth of $k$ independent uniformly distributed elements of $W_N(p)$ is at least $p^{\delta N}$ with probability tending to one as $N\to\infty$.
        \item[(b)] For all sufficiently large $N$ the group $W_N(p)$ satisfies no law of length less than $p^{\delta N}$, in any number of letters.
    \end{enumerate}
\end{theorem}

We have $\log_p|W_N(p)|=(p^N-1)/(p-1)$.
So for each $\delta'<\delta$ and large $N$ the lower bound in (a) is greater than $(\log|W_N(p)|)^{\delta'}$.
Gamburd, Hoory, Shahshahani, Shalev and Vir\'ag \cite[Theorem 6]{GHSSV2009} proved the bounds
$$
    (\beta-o(1))\log\log|W_N(p)|\le\operatorname{girth}\le(1+o(1))(\log|W_N(p)|)^\alpha
$$
with probability tending to one, where $\beta>0$ and $\alpha<1$.
They conjectured that the girth is a power of $\log|W_N(2)|$, up to $o(1)$ in the exponent \cite[Conjecture 25]{GHSSV2009}.
We obtain a lower bound of this form, but we do not know whether the exponent converges.
For the whole infinite tree, Ab\'ert and Vir\'ag \cite{AbVi2005} proved that independent random automorphisms generate a free group with probability one.
Theorem \ref{thm:sylow}(a) is a quantitative form of this fact.
Their heuristic argument also led to a conjecture about the separation of the letters of a word \cite[Conjecture 18]{GHSSV2009}, which we prove in Corollary \ref{cor:amoeba}.
Proposition \ref{prop:complexity} proves their stronger Conjecture 19.
Part (b) is related to a question of Bradford \cite[Question 10.3]{Br2024} about the length of the shortest law of $W_N(2)$.
The word $x^{2^N}$ is a law, so the shortest length lies between $2^{N/7}$ and $2^N$ for large $N$.

Theorem \ref{thm:main} does not give good exponents.
For some words there is a much shorter pair.
Let $C_2\wr\ZZ$ be the lamplighter group with the standard generators $\delta$ of order two and $t$ of infinite order.

\begin{proposition}\label{prop:pair}
    For each $n\ge1$ there are $x,y\in\G$ with $|x|+|y|\le6n^2$ such that $w(x,y)\ne1$ for all words $w$ of length at most $n$ with $w(t,\delta t)\ne1$ in $C_2\wr\ZZ$.
    In particular, all words of length at most $n/2$ in the letters $x,y$, without inverses and including the empty word, represent different elements.
\end{proposition}

The group $\G$ is a torsion group, so it has no free subsemigroup.
The second statement measures how long it looks as if it had one.
If a pair has this property, then the orders of both elements exceed $n/2$, and the lower bound in Corollary \ref{cor:grig} holds for $|x|$ and $|y|$ as well.

\subsection{The idea}
Let $w$ be a reduced word of length $n$.
Choose automorphisms $g_1,\dots,g_k$ at random, one level after another, and follow the path of a vertex under the prefixes of $w$.
On the level $\ell$ the path visits vertices $u_0,\dots,u_n$ of a finite graph.
In the binary model, if $u_i=u_j$ and some edge has been used exactly once between the times $i$ and $j$, then the random choice on the next level separates the two visits with probability at least one half.
If no edge has this property, nothing can be said about the next level.
For an iterated commutator most pairs are of the second kind for a long time.

If the $n+1$ prefixes are separated one by one, this costs up to $n$ levels, and the available elements which act only below a vertex of the level $n$ have length exponential in $n$.
To get by with $O(\log n)$ levels we use a weighted sum over consecutive visits to the same vertex.
At each level some of these gaps disappear, and longer gaps can appear in their place.
With the weight $h^{-3}$ the new gaps cost at most an eighth of the weight just lost.

Section \ref{sec:returns} contains the inequality.
Section \ref{sec:random} applies it to random automorphisms supported on subtrees.
Sections \ref{sec:branch} and \ref{sec:sylow} contain the proofs of Theorems \ref{thm:main} and \ref{thm:sylow}, and Section \ref{sec:pair} the proof of Proposition \ref{prop:pair}.
Section \ref{sec:remarks} describes the accompanying programs and some open questions.

\section{Returns of a reduced path}\label{sec:returns}

Consider a graph, possibly with loops and multiple edges.
Let a path of $n$ steps visit the vertices $u_0,\dots,u_n$, and let $e_t$ be the edge used in the step $t$ from $u_{t-1}$ to $u_t$.
We assume that the path is \emph{reduced}: no step is followed by the same edge in the opposite direction.
Passing a loop twice in the same direction is allowed.

A \emph{return} is a pair of times $0\le i<j\le n$ with $u_i=u_j$, and its \emph{length} is $j-i$.
We identify it with the interval $[i,j]$ and speak of returns contained in other returns.
A return is \emph{good} if some edge occurs exactly once among $e_{i+1},\dots,e_j$, and \emph{bad} otherwise.

\begin{lemma}\label{lem:partner}
    Let $(i,j)$ be a bad return and $i<t<j$.
    Then there is $t'\ne t$ with $i\le t'\le j$ and $u_{t'}=u_t$.
\end{lemma}
\begin{proof}
    Suppose that $u_t$ is visited only at the time $t$ during $[i,j]$.
    Then $u_{t-1}\ne u_t$, so $e_t$ is not a loop.
    If $e_t$ is used in a step $s$ with $i<s\le j$, then $u_t$ is $u_{s-1}$ or $u_s$, hence $s=t+1$ or $s=t$.
    In the case $s=t+1$ the step $t+1$ leads from $u_t$ through $e_t$ back to $u_{t-1}$, which is excluded for a reduced path.
    So $e_t$ is used exactly once and the return is good, a contradiction.
\end{proof}

We shall count only \emph{consecutive} returns, which we call gaps.
A gap is a pair $(i,j)$ with $u_i=u_j$ and $u_t\ne u_i$ for $i<t<j$.
This definition makes sense for any finite sequence of symbols.
Call some gaps bad and the others good.
We assume that a bad gap has length at least two and that each symbol strictly inside it occurs there at least twice.
For reduced paths these assumptions follow from Lemma \ref{lem:partner} and the definition of a gap.
In Section \ref{sec:sylow} we use a different division into good and bad gaps.

\begin{lemma}\label{lem:half}
    The good gaps $(s,t)$ contained in any given bad gap satisfy
    $$
        \sum\frac1{t-s}\ge1 .
    $$
\end{lemma}
\begin{proof}
    Take a shortest bad gap contained in the given one and translate it to $[0,m]$.
    Each interior time is an endpoint of a gap strictly inside $[0,m]$, by taking the previous or the next occurrence of its symbol.
    All these gaps are good by minimality.

    Give time $r$ the weight $f(r)=\min(r,m-r)$.
    The sum of the weights is $D=\lfloor m^2/4\rfloor>0$.
    A gap $(s,t)$ of length $h$ covers weight
    $$
        f(s)+f(t)\le s+m-t=m-h\le D/h ,
    $$
    since $h(m-h)$ is an integer at most $m^2/4$.
    Sum over the interior gaps and divide by $D$.
\end{proof}

Give a gap of length $h$ the weight $h^{-3}$, let $W$ be the total weight and define $W_{\rm good}$ and $W_{\rm bad}$ by restricting the sum.

\begin{proposition}\label{prop:weight}
    We have $W_{\rm bad}\le W_{\rm good}/4$, hence $W_{\rm good}\ge4W/5$.
\end{proposition}
\begin{proof}
    By Lemma \ref{lem:half},
    $$
        W_{\rm bad}\le\sum_I|I|^{-3}\sum_{J\subset I}|J|^{-1}
            =\sum_J|J|^{-1}\sum_{I\supset J}|I|^{-3},
    $$
    where $I$ runs over bad gaps, $J$ over good gaps and $|\cdot|$ denotes length.
    For fixed $J$ of length $g$, let $a_I,b_I$ be the distances between the left endpoints and between the right endpoints of $I$ and $J$, respectively.
    Both are positive since two gaps with a common left or a common right endpoint coincide.
    For the same reason the $a_I$ are distinct and the $b_I$ are distinct.
    Convexity now gives
    $$
        \sum_{I\supset J}\frac1{|I|^3}
        \le\frac12\sum_{I\supset J}\left(\frac1{(g+2a_I)^3}+\frac1{(g+2b_I)^3}\right)
        \le\sum_{r=1}^\infty\frac1{(g+2r)^3}
        \le\frac1{4g^2},
    $$
    where the last bound follows by integration from zero to infinity.
    This proves the proposition.
\end{proof}

A sequence $v_0,\dots,v_n$ \emph{refines} $u_0,\dots,u_n$ if $v_i=v_j$ implies $u_i=u_j$.
Some old gaps can disappear and new ones can form.

\begin{lemma}\label{lem:refine}
    If the gaps lost in a refinement have total weight $L$, the new total weight satisfies
    $$
        W_{\rm new}\le W-\frac78 L .
    $$
\end{lemma}
\begin{proof}
    Each newly formed gap spans at least two consecutive old gaps for the same symbol.
    The first and last of these disappear, since their inner endpoints have a refined symbol different from that of the two outer endpoints.
    If their lengths are $a,b$, the new gap has weight at most
    $$
        (a+b)^{-3}\le\frac1{16}(a^{-3}+b^{-3}).
    $$
    A lost gap can be first at most once and last at most once.
    Thus all newly formed gaps together have weight at most $L/8$.
\end{proof}

\begin{remark}
    The use of weights is important.
    Let $v$ be a closed reduced path which uses each of its edges at least twice, for example the path of a commutator of two loops.
    Let $p$ be a simple path which meets $v$ only at its last vertex, the first vertex of $v$.
    Then $pvp^{-1}$ has at least $|p|$ bad gaps, while the number of good gaps is independent of $p$.
\end{remark}

\section{Random automorphisms}\label{sec:random}

\subsection{Automorphisms supported on subtrees}
Fix $c\ge1$ and $\theta\in(0,1)$.
For every vertex $u$ with $c\mid|u|$ let $\mu_u$ be a probability measure with finite support on the automorphisms of $T$ which fix all vertices not below $u$.
Such an automorphism $\kappa$ fixes $u$ and defines a permutation $z\mapsto z\kappa'$ of $X^c$ by $(uz)\kappa=u(z\kappa')$.
We assume that for independent $\kappa$ with the distribution $\mu_u$ and $y$ uniformly distributed on $X^c$ we have
\begin{equation}\label{eq:theta}
    \PP(y\kappa'=y\pi)\le1-\theta\qquad\text{for every permutation $\pi$ of $X^c$}.
\end{equation}

\emph{Example 1.}
Let $\lambda_u$ be an automorphism which fixes all vertices not below $u$ and moves at least $2\theta d^c$ of the vertices $uz$, $z\in X^c$.
Let $\mu_u$ assign the probability $1/2$ to both $1$ and $\lambda_u$.
If $y\lambda_u'\ne y$, then at most one of the two choices satisfies the equality in \eqref{eq:theta}.
So the probability is at most $(1-2\theta)+\frac12\cdot2\theta=1-\theta$.

\emph{Example 2.}
Let $c=1$ and $d=p$, and let $\kappa$ permute the children of $u$ by a uniformly distributed power of a fixed $p$-cycle and preserve the remaining letters of each vertex below $u$.
Then \eqref{eq:theta} holds with $\theta=1-1/p$.

Let $S$ be a finite set of letters.
Choose independent random automorphisms $\kappa_{x,u}$ with the distributions $\mu_u$, for all $x\in S$ and all vertices $u$ with $c\mid|u|$.
Put
\begin{equation}\label{eq:gx}
    R_{x,j}=\prod_{|u|=cj}\kappa_{x,u},\qquad g_x^{(\ell)}=R_{x,0}R_{x,1}\cdots R_{x,\ell-1}\qquad(x\in S).
\end{equation}
The factors of $R_{x,j}$ commute, and $R_{x,j}$ fixes all vertices of the level $cj$.
Therefore $g_x^{(\ell+1)}$ and $g_x^{(\ell)}$ act in the same way on the level $c\ell$.
Independently of all these choices take a random sequence $z_1,z_2,\dots$ of independent uniformly distributed elements of $X^c$, and put $v_\ell=z_1\cdots z_\ell$.

\subsection{One word}
Let $w$ be a reduced word of length $n\ge1$ in the letters $x^{\pm1}$, $x\in S$, and let $w_t$ be its prefix of length $t$.
Substituting $g_x^{(\ell)}$ for $x$ and applying the prefixes to $v_\ell$ we obtain vertices
$$
    u_t^{(\ell)}=v_\ell\,w_t(g^{(\ell)})\qquad(0\le t\le n).
$$
They form a path in the graph with the vertex set $X^{c\ell}$ and an edge for each pair $(u,x)$, joining $u$ to $ug_x^{(\ell)}$.
This path is reduced because $w$ is reduced.

\begin{proposition}\label{prop:one}
    The probability that the vertices $u_0^{(\ell)},\dots,u_n^{(\ell)}$ are not all different is at most
    $$
        n^4\Big(1-\frac{7\theta}{10}\Big)^\ell .
    $$
    In particular, this bounds the probability that $w(g^{(\ell)})$ fixes $v_\ell$.
\end{proposition}
\begin{proof}
    Let $W_\ell$ be the sum of the weights of the gaps of the path on the level $c\ell$.
    We show that
    \begin{equation}\label{eq:decay}
        \EE W_{\ell+1}\le\Big(1-\frac{7\theta}{10}\Big)\EE W_\ell .
    \end{equation}
    Fix all $\kappa_{x,u}$ with $|u|<c\ell$ and the vertex $v_\ell$.
    This determines the path on the level $c\ell$.
    The next sequence of vertices refines this one because $u_t^{(\ell)}$ is a prefix of $u_t^{(\ell+1)}$.
    We claim that a good gap disappears with conditional probability at least $\theta$.
    Thus the conditional expected loss $L$ in Lemma \ref{lem:refine} is at least $\theta W_{\rm good}$.
    By Proposition \ref{prop:weight}, the conditional expectation of $W_{\ell+1}$ is at most
    $$
        W_\ell-\frac78\theta W_{\rm good}\le(1-7\theta/10)W_\ell .
    $$
    Taking expectations gives \eqref{eq:decay}.

    To prove the claim write $u_t^{(\ell+1)}=u_t^{(\ell)}y_t$ with $y_t\in X^c$.
    Consider the edge $(u,x)$ and its end $u'=ug_x^{(\ell)}$.
    Passing from $u$ to $u'$ on the level $c(\ell+1)$ replaces $y$ by $yB\kappa'_{x,u'}$, where the permutation $B$ of $X^c$ depends only on the fixed choices.
    Different edges correspond to different pairs $(x,u')$, so the permutations $\kappa'_{x,u'}$ which belong to different edges are independent.
    For given values of all $\kappa_{x,u'}$ the map $z_{\ell+1}=y_0\mapsto y_i$ is a bijection of $X^c$.
    Hence $y_i$ is uniformly distributed and independent of all $\kappa_{x,u'}$.

    Let $(i,j)$ be a good gap on the level $c\ell$, and let $e$ be an edge used exactly once between the times $i$ and $j$.
    Fix the $\kappa_{x,u'}$ for all other edges, and denote by $\kappa'$ the permutation which belongs to $e$.
    Then $y_j=y_iA(B\kappa')^{\pm1}D$ with fixed permutations $A,B,D$ of $X^c$.
    The return persists if and only if $y_j=y_i$.
    For the exponent $+1$ this means $y\kappa'=y\pi$, where $y=y_iAB$ and $\pi=B^{-1}A^{-1}D^{-1}$.
    For the exponent $-1$ it means $y\kappa'=y\pi$, where $y=y_iD^{-1}B$ and $\pi=B^{-1}DA$.
    In both cases $y$ is uniformly distributed and independent of $\kappa'$, and \eqref{eq:theta} proves the claim.

    On level zero all vertices coincide and the $n$ gaps have length one, so $W_0=n$.
    If any two vertices coincide, some gap has length at most $n$ and $W_\ell\ge n^{-3}$.
    Markov's inequality gives the bound $n^3\EE W_\ell\le n^4(1-7\theta/10)^\ell$.
\end{proof}

\subsection{All words}
The same estimate, applied independently in many places of the tree, makes the probability small enough for a union bound over all words of length at most $n$.

\begin{proposition}\label{prop:all}
    Let $S$ have $k\ge1$ elements, and let $n\ge1$ and $m,\ell\ge0$ satisfy
    $$
        d^{cm}\ge(n+1)^3\log_2(2k),\qquad n^4\Big(1-\frac{7\theta}{10}\Big)^\ell\le\frac14 .
    $$
    Then with probability at least $1-(2k)^{-(n+1)}$ every nontrivial reduced word of length at most $n$, evaluated at $g^{(m+\ell)}$, moves some vertex of the level $c(m+\ell)$.
\end{proposition}
\begin{proof}
    There are at most $(2k)^{n+1}$ such words.
    Let $w$ be one of them and let $n'\le n$ be its length.
    Fix the choices on the levels less than $cm$.
    The \emph{track} of a vertex $v$ of the level $cm$ is the set of all $v\,w_t(g^{(m)})$, $0\le t\le n'$.
    For given $t,t'$ and $v$ there is exactly one $v'$ with $v'w_{t'}(g^{(m)})=vw_t(g^{(m)})$.
    So the track of $v$ meets at most $(n+1)^2$ tracks, including its own.
    Choosing vertices one after another we find vertices $v^1,\dots,v^M$ with disjoint tracks and
    $$
        M\ge\frac{d^{cm}}{(n+1)^2}\ge(n+1)\log_2(2k) .
    $$

    Let $E_r$ be the event that $w(g^{(m+\ell)})$ fixes all vertices of the level $c(m+\ell)$ below $v^r$.
    It depends only on the $\kappa_{x,u}$ with $u$ below the track of $v^r$, so the events $E_1,\dots,E_M$ are independent.
    We have $\PP(E_r)\le1/4$.
    Indeed, if $w(g^{(m)})$ moves $v^r$, then $E_r$ is empty.
    Otherwise $E_r$ implies that $w$ fixes a random vertex $v^rz_1\cdots z_\ell$.
    The proof of Proposition \ref{prop:one}, started with the path of $v^r$ on the level $cm$, bounds this probability by $n^4(1-7\theta/10)^\ell$.
    The initial weight is at most $n$, since each step ends at most one gap.

    So the word $w$ fixes the whole level $c(m+\ell)$ with probability at most
    $$
        4^{-M}\le(2k)^{-2(n+1)} ,
    $$
    and the sum over all words is at most $(2k)^{-(n+1)}$.
\end{proof}

\section{Branch groups}\label{sec:branch}

\begin{proof}[Proof of Theorem \ref{thm:main}]
    Let $c,C_0,\Lambda$ and $\lambda_u$ be as in Definition \ref{def:lamps}.
    We use the random automorphisms from Example 1, applied to this family of elements.
    The permutation defined by $\lambda_u$ on $X^c$ moves at least two elements, so we can take $\theta=d^{-c}$.
    All the automorphisms $g_x^{(\ell)}$ belong to $G$.

    (a) Let $w$ be a nontrivial reduced word of length $n$, and let $\ell$ be the least number for which the bound in Proposition \ref{prop:one} is less than one.
    Then $\ell\le C_1\log n+C_1$, where $C_1$ depends only on $\theta$.
    Fix a choice of all random elements for which $w(g^{(\ell)})$ moves $v_\ell$.
    For each $j<\ell$ the path of $v_\ell$ uses at most $n$ edges on the level $cj$.
    We replace by $1$ all the elements $\kappa_{x,u}$ which belong to edges not used by the path.
    Here the factor for the edge $(u,x)$ is indexed by $x$ and its positive end $ug_x^{(j)}$.
    Indeed, each positive step applies its factors in increasing order of level, and each negative step applies their inverses in decreasing order.
    At level $cj$ the vertex at which that factor acts is the positive end of the projected edge in either case.
    Thus no deleted factor acts nontrivially at its place in the original computation, and the path is unchanged.
    The sum of the lengths of the new elements $g_x^{(\ell)}$ is at most
    \begin{equation}\label{eq:cost}
        \sum_{j<\ell}n\,C_0\Lambda^{cj}\le C_0\,\ell\, n\Lambda^{c\ell},
    \end{equation}
    and this is bounded by a polynomial in $n$.
    Neither the number $\ell$ nor the bound depends on the number of letters.

    (b) Choose the least $m$ and $\ell$ which satisfy the assumptions of Proposition \ref{prop:all}, and fix a choice of the random elements for which its conclusion holds.
    The length of each $g_x^{(m+\ell)}$ is at most
    $$
        \sum_{j<m+\ell}d^{cj}C_0\Lambda^{cj}\le C_0(m+\ell)(d\Lambda)^{c(m+\ell)} .
    $$
    Since $m+\ell\le C_2\log(n\log_2(2k))+C_2$, this is polynomial in $n\log_2(2k)$.
\end{proof}

\begin{proposition}\label{prop:regular}
    Let a finitely generated group $G$ of automorphisms of $T$ be weakly regular branch over a finitely generated subgroup $K$.
    Then $G$ satisfies (L).
\end{proposition}
\begin{proof}
    The maps $\iota_x\colon K\to K$ are homomorphisms.
    If $\Lambda\ge1$ bounds the lengths of the images of the generators of $K$, then $|\iota_x(k)|_K\le\Lambda|k|_K$ for all $x\in X$ and $k\in K$.
    Take $\kappa\in K$ with $\kappa\ne1$, choose $c$ such that $\kappa$ moves some vertex of the level $c$, and put
    $$
        \lambda_u=\iota_{x_1}(\iota_{x_2}(\cdots\iota_{x_m}(\kappa)\cdots))\qquad\text{for } u=x_1\cdots x_m .
    $$
    This element acts below $u$ as $\kappa$ and fixes all vertices not below $u$.
    Its length in $K$ is at most $\Lambda^{|u|}|\kappa|_K$, and the length in $G$ is at most a constant times larger.
\end{proof}

A group is regular branch over $K$ if, in addition, $K$ has finite index in $G$ and $G$ acts transitively on each level.
A subgroup of finite index in a finitely generated group is finitely generated, so Theorem \ref{thm:main} applies.

\subsection{The first Grigorchuk group}
Let $X=\{0,1\}$.
The \emph{section} of an automorphism $g$ at $u$ is the automorphism $g|_u$ with $(uv)g=(ug)(v\,g|_u)$.
We write $g=(g|_0,g|_1)$ if $g$ fixes the vertices $0$ and $1$.
The group $\G$ is generated by the involution $a$, which exchanges the first letters $0,1$ and has trivial sections, and by
$$
    b=(a,c),\qquad c=(a,d),\qquad d=(1,b).
$$
We have $b^2=c^2=d^2=bcd=1$ and $(ad)^4=1$.

\begin{lemma}\label{lem:grig}
    For each vertex $u$ there is $\lambda_u\in\G$ of length less than $6\cdot2^{|u|}$ which fixes all vertices not below $u$ and moves all four vertices $uz$ with $|z|=2$.
\end{lemma}
\begin{proof}
    Define a substitution on words by
    $$
        \varphi(a)=aca,\qquad\varphi(b)=d,\qquad\varphi(c)=b,\qquad\varphi(d)=c .
    $$
    Computing the sections of the four images, we see that $\varphi(v)=(v',v)$ for every word $v$, where $v'$ arises from $v$ by the replacements $a\mapsto d$, $b\mapsto1$, $c\mapsto a$, $d\mapsto a$.
    Put $\kappa=(ab)^2=(ca,ac)$.
    It fixes the vertices $0,1$ and moves all vertices of the second level.
    We show that $\varphi^i(\kappa)'=1$ for all $i\ge0$.
    Let $\alpha_i=\varphi^i(a)'$ and $\beta_i=\varphi^i(b)'$.
    From $\varphi^{i+1}(a)=\varphi^i(a)\varphi^i(c)\varphi^i(a)$ and $\varphi^i(c)=\varphi^{i-1}(b)$ for $i\ge1$ we get $\alpha_{i+1}=\alpha_i\beta_{i-1}\alpha_i$.
    The words $\varphi^i(b)$ are $b,d,c,b,d,c,\dots$, so $\beta_i$ is $1$ if $3\mid i$ and $a$ otherwise.
    Thus $\alpha_0,\alpha_1,\dots$ are
    $$
        d,\quad dad,\quad 1,\quad a,\quad a,\quad 1,\quad a,\quad a,\quad 1,\ \dots
    $$
    Consequently $\varphi^i(\kappa)'=(\alpha_i\beta_i)^2$ is $d^2$, $(dada)^2$, $a^2$, $a^2$ or $(aa)^2$, and all these elements are trivial.

    It follows by induction that $\varphi^i(\kappa)$ acts as $\kappa$ below the vertex $1^i$ and fixes all vertices not below it.
    When $\varphi$ is applied to a word in which $a$ alternates with $b,c,d$, the result is again such a word and has twice the length.
    So the length of $\varphi^i(\kappa)$ is at most $4\cdot2^i$.
    The group $\G$ acts transitively on the $2^i$ vertices of the level $i$, so there is $h\in\G$ of length less than $2^i$ with $1^ih=u$.
    The element $\lambda_u=h^{-1}\varphi^i(\kappa)h$ has the required properties.
\end{proof}

\begin{proof}[Proof of Corollary \ref{cor:grig}]
    The lower bound was proved in \cite{Bo2026}.
    By Lemma \ref{lem:grig} we can apply the proof of Theorem \ref{thm:main}(a) with $c=2$, $\theta=1/2$, $C_0=6$ and $\Lambda=2$.
    Put $q=1-7/20=13/20$.
    Minimality of $\ell$ gives $n^4q^{\ell-1}\ge1$.
    Since $q^{13}<4^{-4}$, we have $4^{\ell-1}\le n^{13}$.
    The sum in \eqref{eq:cost} is now $\sum_{j<\ell}6n\cdot4^j<2n\cdot4^\ell\le8n^{14}$.
\end{proof}

\subsection{The Basilica group}
This group is generated by $a=(1,b)$ and the automorphism $b$ which exchanges the first letters $0,1$ and has the sections $b|_0=1$, $b|_1=a$.
It is torsion-free, amenable and has no nonabelian free subgroup \cite{BaVi2005,GrZu2002}.

\begin{proposition}\label{prop:basilica}
    The Basilica group satisfies (L), so its lawlessness growth is at most polynomial.
\end{proposition}
\begin{proof}
    We have $b^2=(a,a)$.
    Let $\varphi$ be the endomorphism of the free group on $a,b$ with $\varphi(a)=b^2$ and $\varphi(b)=a$.
    For a word $v$ in the commutator subgroup of the free group, the first section of $\varphi(v)=(v(a,1),v(a,b))$ is a power of $a$ with the exponent zero.
    So $\varphi(v)=(1,v)$ and $b\varphi(v)b^{-1}=(v,1)$.
    Both words belong to the commutator subgroup and have length at most $2|v|+2$.
    Starting with $\kappa=a^{-1}b^{-1}ab$ and iterating we obtain for each vertex $u$ an element $\lambda_u$ of length at most $6\cdot2^{|u|}$, which acts below $u$ as $\kappa$ and fixes all vertices not below $u$.
    Now $a$ exchanges the vertices $10$ and $11$ and fixes $00$ and $01$.
    Its conjugate $b^{-1}ab$ exchanges $00$ and $01$ and fixes the other two.
    Hence $\kappa$ moves all vertices of the second level.
\end{proof}

\section{Sylow subgroups of symmetric groups}\label{sec:sylow}

In Example 2 of Section \ref{sec:random} the automorphisms $g_x^{(N)}$, restricted to the first $N$ levels, are independent and uniformly distributed in $W_N(p)$.
Indeed, each element of $W_N(p)$ has a unique representation as a product $R_0R_1\cdots R_{N-1}$, where $R_j$ permutes the children of the vertices of the level $j$ by powers of the fixed cycle and preserves all the other letters.

\begin{proof}[Proof of Theorem \ref{thm:sylow}]
    We have $c=1$, $d=p$ and $\theta=1-1/p\ge1/2$.
    Let $q=1-7\theta/10$ and $\tau=4\log p/|\log q|$, so that $n^4=q^{-\tau\log_p n}$.

    (b) If $w$ has length $n$ and $n^4q^N<1$, then $w$ is not a law by Proposition \ref{prop:one}.
    This holds if $n<p^{\delta N}$ with $\delta<1/\tau$ and $N$ is sufficiently large.

    (a) Let $\delta<1/(3+\tau)$ and let $n$ be the integer part of $p^{\delta N}$.
    Let $m$ be the least number with $p^m\ge(n+1)^3\log_2(2k)$, and let $\ell=N-m$.
    Then $m=3\delta N+O(1)$ and $\ell=(1-3\delta)N-O(1)$ as $N\to\infty$ for fixed $k$.
    Since $1-3\delta>\tau\delta$, the second condition of Proposition \ref{prop:all} holds for large $N$.
    So with probability at least $1-(2k)^{-(n+1)}$ the girth is greater than $n$, and $n\to\infty$.

    For $p=2$ we have $q=13/20$ and $q^{13}<2^{-8}$.
    Therefore $\tau<13/2<7$ and $3+\tau<10$.
\end{proof}

\subsection{Separation of the letters}
In the model of \cite[Section 5]{GHSSV2009}, a word is a reduced sequence of oriented letters, called bases there.
Two inverse letters have the same underlying base.
A word is free in this model if its underlying bases are all different.
At each step one forms two copies, indexed by $0$ and $1$, and chooses an independent fair bit for each underlying base.
To read a child, start in one of the copies and change copies whenever the bit is one, just after reading a positive letter and just before reading a negative letter.
The two children start in opposite copies.
The new base records both the old base and the copy in which it was read.
In particular, the children are again reduced.

This is precisely the rule for the edges of the path in Example 2 with $p=2$.
The new base records the edge $(u,x)$ and the copy of the vertex $u$ from which that edge is traversed in the positive direction.
Along a uniformly chosen line of descent each successive starting bit is independent and uniform, and the crossing bits for distinct current bases are independent.
This identification needs only the law of one line of descent.

\begin{corollary}\label{cor:amoeba}
    For a uniformly chosen descendant in generation $\ell$ of a word of length $n\ge1$, the probability that not all bases are different is at most $n^4(13/20)^\ell$.
    In particular, Conjecture 18 of \cite{GHSSV2009} holds.
\end{corollary}
\begin{proof}
    If a path visits distinct vertices, then it uses distinct edges.
    Apply Proposition \ref{prop:one} with $p=2$.
    For $n\ge2$ the bound is at most $1/2$ once $\ell\ge5\log n/\log(20/13)$, and for $n=1$ the original word is free.
    The existence of a free descendant is at least as likely as the event that the chosen descendant is free.
\end{proof}

We can also give the integer-valued complexity function asked for in \cite[Conjecture 19]{GHSSV2009}.

\begin{proposition}\label{prop:complexity}
    There is a nonnegative integer function $\chi$ on reduced words which vanishes exactly on free words, with $\max_{|w|\le n}\chi(w)=O(\log n)$.
    Neither child has larger complexity than its parent.
    If $\chi(w)>0$, then with probability at least $1/2$ both children have complexity at most $\chi(w)-1$.
\end{proposition}
\begin{proof}
    Apply Section \ref{sec:returns} to the sequence of underlying bases in the word, indexed by their positions.
    A gap joins successive occurrences of the same base.
    It disappears precisely when these two letters are read in different copies.
    This event is the same for both children.
    Its indicator is a linear form over $\mathbb F_2$ in the crossing bits, namely the sum of the bits at crossings between reading the two letters.

    Call a gap good if its form is nonzero.
    For equal orientations exactly one endpoint contributes its bit and this bit does not occur inside.
    For opposite orientations the two endpoint contributions cancel or are both absent.
    In this case the gap has an interior position because the word is reduced.
    If the form vanishes, each interior base occurs an even number of times inside the gap.
    Thus the bad gaps satisfy the hypotheses of Proposition \ref{prop:weight}.

    Let $L(x)$ be the total weight of the gaps lost for a bit vector $x$.
    Its expectation is $W_{\rm good}/2\ge2W/5$.
    Choose $z$ with $L(z)\ge2W/5$.
    For every $x$ we have $L(x)+L(x+z)\ge L(z)$, since each form taking value one at $z$ takes value one at exactly one of $x,x+z$.
    Translation preserves the uniform law, so $L(x)\ge W/5$ with probability at least $1/2$.
    By Lemma \ref{lem:refine}, the weight never increases and with this probability it drops to at most $33W/40$ in both children.

    Put $\chi(w)=0$ when $W=0$ and otherwise set
    $$
        \chi(w)=1+\left\lfloor\log_{40/33}(n^3 W)\right\rfloor,\qquad n=|w|.
    $$
    The length stays fixed, and $n^{-3}\le W\le n$ whenever a gap exists.
    These facts give all the assertions.
\end{proof}

\begin{remark}
    The stabilizer of a vertex in a $p$-group acting on $p^\ell$ points is subnormal.
    So Proposition \ref{prop:one} has the following consequence for a free group $F$.
    For every prime $p$ there is $C$ such that each nontrivial element of length $n\ge1$ with respect to a free basis lies outside some subnormal subgroup of $F$ of $p$-power index at most $Cn^C$.
\end{remark}

\section{An explicit pair}\label{sec:pair}

Here we prove Proposition \ref{prop:pair}.
The construction is based on an idea of Lysionok, see \cite[proof of Theorem 7.8]{BaSu2001}.
For a list $x_1,\dots,x_r$ of letters $b,c,d$ we write
$$
    [x_1,\dots,x_r]=ax_1ax_2\cdots ax_r .
$$
We also need the cycle $\tau\colon b\mapsto c\mapsto d\mapsto b$.
The element $ax\,ay$ fixes the vertex $1$, and its section there is $h(x)\tau(y)$, where $h(b)=h(c)=a$ and $h(d)=1$.

\begin{lemma}\label{lem:lys}
    Let $V=[x_1,\dots,x_r]$, where $r$ is odd, exactly one $x_i$ is $d$, and the others belong to $\{b,c\}$.
    There is an element $V'=[x_1',\dots,x_{4r+1}']$ of the same form with
    $$
        111\,V'^2=111,\qquad V'^2|_{111}=V .
    $$
\end{lemma}
\begin{proof}
    Consider the sets $\mathsf B=\{b,c\}$, $\mathsf C=\{b,d\}$ and $\mathsf D=\{c,d\}$, which satisfy $\tau(\mathsf C)=\mathsf B$ and $\tau(\mathsf D)=\mathsf C$.
    Replace each $x_i$ by the sequence of eight sets
    $$
        \mathsf B,\mathsf C,\mathsf B,\mathsf D,\mathsf B,\mathsf C,\mathsf B,\{x_i\} .
    $$
    Choose a letter from each set and form the corresponding element $[\,\cdot\,]$.
    We take the section at $1$ three times.
    Each time the letters at the odd places give $a$, and $\tau$ is applied to the letters at the even places.
    After the first section the sets are $\mathsf B,\mathsf C,\mathsf B,\{\tau(x_i)\}$, after the second $\mathsf B,\{\tau^2(x_i)\}$, and after the third $\{\tau^3(x_i)\}=\{x_i\}$.
    So the element fixes $111$ and has the section $V$ there, for every choice of the letters.

    The only set $\{d\}$ is now replaced by the three sets $\{b\},\{d\},\{c\}$.
    This does not change the first section, because together with the preceding letter from $\mathsf B$ these letters give $a\tau(b)\cdot h(d)\tau(c)=acd=ab=a\tau(d)$.
    We obtain a list of $8r+2$ sets.
    All the sets at odd places are $\mathsf B$, except for the set $\{d\}$ in the inserted triple.

    We choose the letters so that the first half of the list is equal to the second.
    The places $s$ and $s+4r+1$ have different parity.
    If the odd one of them carries $\mathsf B$, then the other carries one of the sets $\mathsf C$, $\mathsf D$, $\{b\}$, $\{c\}$, and there is a common element of $\mathsf B$.
    Let $x_i=d$.
    The middle of the triple is at the place $8i+1$.
    Its partner is at the place $8i+1\pm(4r+1)$, which was the place $8i\pm4r$ before the insertion.
    Since $r$ is odd, this number is $4$ modulo $8$, so the partner is $\mathsf D$ and contains $d$.
    Thus the whole element is a square $V'^2$, and $V'$ has the required form.
\end{proof}

\begin{proof}[Proof of Proposition \ref{prop:pair}]
    Start with $V_1=[d]=ad$ and apply Lemma \ref{lem:lys} repeatedly.
    We get elements $V_m$ given by words of length $2(4^m-1)/3$.
    Let $o=111\cdots$ be the infinite path in the tree, and $o_j=oV_m^j$ for $j\in\ZZ$.
    We claim that for $0<|j|<2^m$ the first letter $0$ of $o_j$ is preceded by exactly $3\nu$ letters $1$, where $2^\nu$ is the largest power of two dividing $j$.
    For odd $j$ the element $V_m^j$ exchanges the first letters, since the list has odd length, and $\nu=0$.
    For even $j$ we have $m\ge2$, the element $V_m^j$ fixes $111$ and its section there is $V_{m-1}^{j/2}$, so the claim follows by induction on $m$.

    The generator $d$ has the section $d$ at $111$ and the section $1$ at $0$.
    So it fixes $o$ and all $o_j$ with $0<|j|<2^m$, and in the latter case its sections at sufficiently long prefixes of $o_j$ are trivial.
    Its sections at the prefixes of $o$ are $b$, $c$ or $d$, and they are never trivial.

    Let $m$ be the least number with $2^m>n$, and put $x=V_m$ and $y=dV_m$.
    Then $2^m\le2n$ and
    $$
        |x|+|y|\le\frac{4(4n^2-1)}3+1\le6n^2 .
    $$
    Let $w$ be a word of length at most $n$ in two letters with $w(t,\delta t)\ne1$, and let $s$ be the exponent of $t$ in $w(t,\delta t)$, that is, the sum of all exponents in $w$.
    If $s\ne0$, then $w(x,y)$ sends $o$ to $o_s\ne o$, because $d$ fixes all the points on the way and $0<|s|\le n$.

    Let $s=0$.
    We follow the letters of $w(t,\delta t)$ from left to right and record the current exponent of $t$, starting with $0$.
    The lamp in the position $i$ is switched whenever $\delta$ occurs at the moment with the exponent $i$.
    Since $w(t,\delta t)\ne1$, there is $i$ such that this happens an odd number of times.
    We have $|i|\le n$.
    Consider the path of the point $o_{-i}$ under $w(x,y)$.
    All its points are of the form $o_j$ with $|j|\le n$, since any two partial exponent sums differ by at most the number of letters of $w$ between them.
    Thus $d$ fixes each point where it is applied, and is applied at $o_0=o$ exactly when $\delta$ switches the lamp at $i$.
    We compute the section of $w(x,y)$ at a long prefix of $o_{-i}$, which is mapped to itself.
    At a point different from $o$ the letter $d$ has a trivial section.
    Let $H_j$ be the section of $V_m^j$ at the long prefix of $o$.
    The section of $V_m$ at the prefix of $o_j$ is $H_j^{-1}H_{j+1}$.
    Therefore the product telescopes between consecutive visits to $o$, and the section of $w(x,y)$ is
    $$
        H_{-i}^{-1}\,\rho^{\,r}H_{-i},
    $$
    where $\rho\in\{b,c,d\}$ is the section of $d$ at the prefix of $o$ and $r$ is odd.
    This element is not trivial.

    For the last assertion take two different words $v,v'$ in $x,y$ without inverses, of length at most $n/2$.
    The elements $v(t,\delta t)$ and $v'(t,\delta t)$ are different.
    Indeed, the exponent of $t$ gives the length of the word, and the lamps in the positions $0,1,\dots$ show the places of the second letter.
    So the reduced form of $v'v^{-1}$ satisfies the assumption.
\end{proof}

\section{Programs and questions}\label{sec:remarks}

The file \texttt{anc/E024Returns.lean} formalizes Lemmas \ref{lem:partner} and \ref{lem:half}, Proposition \ref{prop:weight} and Lemma \ref{lem:refine} in Lean 4 with Mathlib.
It also verifies the counting argument using a translate in Proposition \ref{prop:complexity}.
The probabilistic and group-theoretic conclusions are outside the formalization.
The program \texttt{check\_e024.py} uses only the standard library of Python and exact arithmetic.
It tests the statements of Section \ref{sec:returns} on several thousand paths, the complexity decrease for short words, Proposition \ref{prop:one} for short words on the first levels, the elements $\lambda_u$ for the Grigorchuk and Basilica groups up to the fifth level, the elements $V_m$ for $m\le5$, and the numerical constants.
The proofs do not depend on it.

Some questions remain.
\begin{enumerate}
    \item What is the infimum of the exponents $\alpha$ with $\A_\G(n)\le Cn^\alpha$?
    By Corollary \ref{cor:grig} it lies between $0.853$ and $14$.
    For words with nonzero image in the abelianization of the free group the growth is $o(n)$ by \cite[Corollary 1.2]{Bo2026}.
    \item Is the shortest law of $W_N(2)$ of length $2^N$?
    This would follow from \cite[Conjecture 27]{GHSSV2009}.
    \item Does the logarithm of the girth of a random $k$-tuple in $W_N(p)$, divided by $N$, converge in probability?
    \item Let $G$ be weakly regular branch over a subgroup which is not finitely generated.
    Is the lawlessness growth of $G$ still at most polynomial?
\end{enumerate}

\end{document}